\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,amsmath,amssymb,mathtools,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[width=156mm,height=238mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{marine}{RGB}{26,71,102}
\hypersetup{colorlinks=true,allcolors=marine,pdftitle={CGI 98 — One Finite Nilpotent Galois Extension Stabilizes Factorizations in Every Degree},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}\newtheorem{example}[theorem]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\nil}{\mathcal N}
\newcommand{\univ}{\mathcal U}
\newcommand{\Br}{\operatorname{Br}}

\numberwithin{equation}{section}
\title[CGI 98 --- Stabilizing polynomial factorizations]{CGI 98 --- One Finite Nilpotent Galois Extension\\
Stabilizes Factorizations in Every Degree}
\author{Rui Hao}\date{2 January 2027}
\dedicatory{\upshape This is the ninety-eighth paper in the series \emph{Complex Geometry of Integers}.}
\begin{document}
\begin{abstract}
Fix a finite cover $f:X\to\mathbb P^1$ of complex curves. One finite
nilpotent Galois extension of $\mathbb C(x)$ stabilizes the factorization
of $g(T)-f$ over $\mathbb C(X)$ under all nilpotent Galois
base changes from $\mathbb C(x)$. The degree of $g$ is arbitrary.
We require that the multiplicities in each finite fiber of $g$
have greatest common divisor one. We also allow prescribed ramification
and reduce the family to finitely many polynomial tests.
A least stabilizing field exists under a transitivity condition and
can fail to exist in general. In the tower of roots of $x$ there is
always a least stabilizing level for the admissible family. At level
$m$ the complete factorization depends only on the greatest common
divisor of $m$ and that level. Finally, for each $r\ge 2$ we construct
a pair for which the maximum number of factors under base changes
of nilpotency class at most $c$ is $1+2^c$ for $0\le c\le r$.
\end{abstract}
\maketitle

\subsection*{One factor, six factors, one factor}
Let $K=\C(x,y)$ with $y^6=x(x-1)$. Factor $T^6-(x-1)$ over
$K(x^{1/m})$ for three choices of $m$, starting each time from $K$.
\[
\begin{array}{@{}lccc@{}}
\toprule
 m&5&6&7\\
\midrule
 \text{Number of irreducible factors}&1&6&1\\
 \text{Degrees}&6&1,1,1,1,1,1&6\\
\bottomrule
\end{array}
\]
At level six the element $y/x^{1/6}$ is a root. Multiplication by
the sixth roots of unity gives all the others. Level seven does
not contain level six. Adjoining both radicals gives level $42$,
where all six linear factors persist. In this example the number
of factors is $\gcd(m,6)$, as proved in Example~\ref{sharp}.
Theorem~\ref{minimal} gives a gcd rule for the factors themselves.

\subsection*{Two, three, five and nine factors}
A different pattern appears when the complexity of the Galois group
is allowed to increase. For the degree-$32$ example of
Theorem~\ref{dihedral}, one factor of degree $24$ persists.
The other eight roots split into successively smaller orbits.
\[
\begin{array}{@{}lcccc@{}}
\toprule
 \text{Maximum nilpotency class }c&0&1&2&3\\
\midrule
 \text{Largest attainable factor count}&2&3&5&9\\
 \text{Degrees besides }24\text{ at the maximum}&8&4,4&2,2,2,2&
 \underbrace{1,\ldots,1}_{8}\\
\bottomrule
\end{array}
\]
Class zero permits only the trivial extension. Class at most one
permits all abelian extensions. In this example a dihedral group
of order $16$ realizes the final factorization.

\section{The uniform bound}

Let $F=\C(x)$ and let $K=\C(X)$ be a finite extension, where
$X$ is a smooth connected projective curve and $x$ pulls back
to $f\in K$. All fields lie in a fixed algebraic closure of $F$.
Let $G$ be the Galois group of the normal closure of $K/F$,
acting on the sheets of $f$. Choose any set $S\subset\PP^1(\C)$
containing $\infty$. Write $\nil_S$ for the compositum of all
finite Galois extensions of $F$ with nilpotent group and
ramification confined to $S$. We call these finite extensions
allowed. Finite composita of allowed extensions are allowed.

A nonconstant polynomial $g\in\C[T]$ is admissible if
\begin{equation}\label{gcd}
       \gcd_{g(t)=b}\operatorname{ord}_t(g-b)=1
                  \qquad(b\in S\setminus\{\infty\}).
\end{equation}
For example, when $S=\{0,\infty\}$ we exclude proper powers
up to a constant. When $S=\PP^1(\C)$ we exclude all translates
of such powers. For an allowed field $L$, say that $L$ stabilizes
$g$ if the monic irreducible factors of $g(T)-f$ over $KL$
remain irreducible over $K\nil_S$.

\begin{theorem}\label{uniform}
Put $B=\{\infty\}\cup(S\cap\Br(f))$. Form the compositum $\univ$
of the allowed fields ramified only over $B$ whose degrees divide
$|G|$. Then $\univ/F$ is finite and stabilizes every admissible
polynomial. For each individual $g$ a single field in the defining
list of $\univ$ suffices.
\end{theorem}

The degree restriction is on the fields used to form the
compositum. The branch set and the degree restriction both
depend only on the fixed cover. In particular, new branch
values of $g$ require no enlargement of this list.

Let $\Gamma=\Gal(\overline F/F)$, $J=\Gal(\overline F/\nil_S)$
and let $R$ be the image of $J$ in $G$. For unrestricted $S$,
$R$ is the nilpotent residual of $G$, the last term of its
lower central series. In general one first kills the normal
subgroup generated by inertia outside $S$ and then takes the
inverse image of the nilpotent residual. Indeed this computes
the largest allowed quotient of $G$.

\begin{theorem}\label{finite}
There is a finite list of admissible polynomials $C$, up to
affine changes of variable, with $\deg C$ dividing $|R|$ and
branch values in $\Br(f)\cup\{\infty\}$. Every admissible $g$
has a decomposition $g=C\circ h$ with $C$ on the list such
that, over every $KL$ with $L$ allowed, the irreducible factors
of $g(T)-f$ are obtained by substituting $h(T)$ into those
of $C(T)-f$, up to scalar factors. This also holds over
$K\nil_S$.

If $R$ is transitive on the sheets of $f$, there is a least
allowed field stabilizing all admissible $g$. It can be computed
from the marked branch permutations of $f$ and the membership
of its branch values in $S$.
\end{theorem}

Factorization in separated variables is closely tied to
permutation actions on fibers. Fried and Gu\v{s}i\'c \cite{FG}
develop this method for Schinzel's problem. Behajaina, K\"onig
and Neftin \cite{BKN} solve the Davenport--Lewis--Schinzel
problem for two polynomials over $\C$. Pakovich \cite{Pa} studies
genera of components of fiber products. For power maps, the
pullback property in Zannier \cite[Proposition 2.1]{Za} tests
irreducibility for a fixed cover. Our question allows the second
polynomial to vary and asks for a single base change retaining
all the factors. The examples in Section~\ref{examples} use
compositions with Chebyshev polynomials of arbitrarily large
power-of-two degree.

\subsection*{Relation to complex root towers}
The coordinates in \cite{H86} separate points of an inverse limit
of compatible complex roots. The finite descent results of
\cite{H87,H90} treat multivalued observations with leafwise
holomorphic coefficients, and \cite{H90} studies which sheets
of a cover these observations distinguish. Here the objects
that descend are the individual monic irreducible factors of
$g(T)-f$. In the root tower, \eqref{gcdrule} determines their
dependence on the level. More generally we allow nonabelian
nilpotent groups. All base changes in this paper start over $F$.
An arbitrary nilpotent extension of $K$ could give a finer
factorization.

\section{Reduction to a finite action}

We use two elementary facts about the group $J$. In any finite
quotient of $\Gamma$, the quotient by the image of $J$ is allowed.
Indeed its fixed field is contained in $\nil_S$, hence in a finite
compositum of allowed fields. For any nonconstant polynomial $g$
the group $\Gamma$ acts transitively on the roots $\Omega$ of
$g(T)-x$, since $[\C(T):\C(g(T))]=\deg g$.

\begin{lemma}\label{transitive}
The group $J$ acts transitively on $\Omega$ if and only if
$g$ is admissible.
\end{lemma}
\begin{proof}
If $J$ has several orbits, the induced transitive group on
these orbits is nilpotent. A point stabilizer lies in a maximal
proper subgroup, which in a finite nilpotent group is normal
of prime index. Thus the root field $\C(T)$ contains an allowed
cyclic extension of $F$ of prime degree $p$. By L\"uroth's
theorem the intermediate curve is a projective line. Its map
to the $x$-line has a unique point over infinity and may be
written as a polynomial. The cyclic group fixes this point and,
in an affine coordinate, acts by rotations about its finite
fixed point. The map is therefore $z\mapsto b+z^p$ after an
affine change, with $b\in S$. This contradicts \eqref{gcd}.
Conversely, failure at $b$ gives $g-b=h^p$ for a prime $p$
and a polynomial $h$. Then $\C(T)$ contains the allowed
extension $F((x-b)^{1/p})$, which precludes transitivity.
\end{proof}

For the remainder of this section fix an admissible $g$. Write $\rho:\Gamma\to G$ for the fixed action and set
\[
             J_0=J\cap\ker\rho,\qquad Y=J_0\backslash\Omega .
\]
The notation means the set of $J_0$-orbits. Since $J_0$ is
normal, $\Gamma$ acts on $Y$. Let $\Delta$ be its simultaneous
image in $G\times\Sym(Y)$. The image of $J$ in $\Delta$
projects isomorphically onto $R$, because $J_0$ acts trivially
on $Y$. We identify this image with $R$. By Lemma~\ref{transitive}
it acts transitively on $Y$. In particular $|Y|$ divides $|R|$.

\begin{lemma}\label{quotient}
The field $L_g$ corresponding to the quotient $\Delta/R$ is
allowed, has degree dividing $|G|$ and is unramified outside $B$.
\end{lemma}
\begin{proof}
Let $H$ be the kernel of $\Delta\to G$. It commutes with $R$,
since both are normal and $H\cap R=1$. The action of $H$ on
$Y$ is faithful. An element fixing one point fixes its entire
$R$-orbit, hence is the identity. Thus $|H|$ divides $|Y|$,
and
\[
                   |\Delta/R|=\frac{|G|\,|H|}{|R|}
                             \quad\text{divides } |G|.
\]
The quotient is allowed by the definition of $J$. At any finite
$b\in S\setminus\Br(f)$ a generator of inertia maps into $H$.
If its order there is $l$, every cycle on $Y$ has length $l$.
The equivariant map $\Omega\to Y$ implies that all cycle lengths
on $\Omega$ are multiples of $l$. Those lengths are the
multiplicities over $b$, so \eqref{gcd} gives $l=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{uniform}]
Write $G_*$ for a point stabilizer of the chosen sheet of $f$,
so that $\Gamma_K=\Gal(\overline F/K)=\rho^{-1}(G_*)$.
Factors over $KL$ correspond to the orbits of
$\Gamma_K\cap\Gamma_L$ on $\Omega$.
Every such subgroup contains $J_0$, so its orbits are the full
inverse images of its orbits on $Y$.

The groups $\Gamma_{L_g}$ and $J$ have the same image $R$ in
$\Delta$. After intersection with $\Gamma_K$ their images
are still the same, because membership in $\Gamma_K$ is tested
in the first coordinate of $\Delta$. Thus the factorization
over $KL_g$ is final. There are only finitely many covers of
bounded degree unramified off $B$ up to isomorphism, by finite
generation of the fundamental group of the punctured sphere.
Each Galois cover gives just one field in the chosen closure.
Lemma~\ref{quotient} now proves the theorem.
\end{proof}

\section{Finite tests and least fields}

\begin{proof}[Proof of Theorem~\ref{finite}]
The quotient $\Omega\to Y$ gives an intermediate cover of
$g$. As in Lemma~\ref{transitive}, the intermediate curve is
rational and has one point above infinity. Thus
\[
                    g=C\circ h,\qquad \deg C=|Y|
\]
with polynomials $C,h$. Each block is a full fiber of $h$
over one root of $C(T)-x$. Multiplicities in a composition
multiply, so $C$ satisfies \eqref{gcd}. The orbit argument in
Theorem~\ref{uniform} proves the substitution assertion,
including irreducibility after substitution.

The two projections $\Delta\to G$ and $\Delta\to\Delta/R$
have kernels with trivial intersection. Thus the splitting
field of $C(T)-x$ lies in the compositum of the normal closure
of $K$ and $L_g$. In particular $\Br(C)\subseteq
\Br(f)\cup\{\infty\}$. One obtains the list by taking all
transitive actions of the Galois group of the normal closure
of $K$ composed with $\univ$, of degrees dividing $|R|$.
Retain the actions for which inertia at infinity is a single
cycle, the finite inertia permutations at points of $S$ pass
\eqref{gcd}, and the total index of all branch permutations is
$2|Y|-2$, with index equal to degree minus number of cycles.
Here $|Y|$ denotes the degree under consideration.
The last test is the genus zero criterion by Riemann--Hurwitz.
These tests give polynomial covers up to an affine change in the
source. They include the degree one cover. The enumeration uses
only finite permutation data. To obtain $\univ$ enumerate
the transitive regular actions of degree dividing $|G|$ on the
marked punctured sphere with group nilpotent and the specified
ramification restriction, and take the simultaneous image.

For the least field, suppose $R$ is transitive on the sheets
$\mathcal X$ of $f$. For each polynomial test $C$ with root set
$Y$, form the set
\[
                      \mathcal D_C=J\backslash(\mathcal X\times Y)
\]
of orbits for the diagonal action. The action of $\Gamma$ on
this finite set gives an allowed Galois field $E_C$, the fixed
field of the kernel. To compute the image of $J$ on the common
finite cover one takes the largest allowed quotient as in
Section~1, using the normal subgroup killed by that quotient.

Every $J$-orbit meets $\{x_*\}\times Y$ for a fixed sheet
$x_*$, by transitivity. Its intersection is a single
$J\cap\Gamma_K$ orbit there. For any allowed $L$, the analogous
statement holds for $\Gamma_L$, since $J\subseteq\Gamma_L$.
Consequently stabilization of $C$ is equivalent to $\Gamma_L$
preserving each member of $\mathcal D_C$, or $E_C\subseteq L$.
By substitution the compositum of the finitely many $E_C$
is the least allowed field for the entire family.
\end{proof}

\subsection*{Failure of a least field}
Take unrestricted $S$, $g(T)=T^3-3T$, $g(u)=x$, and
$K=F(u,\sqrt x)$. The two simple critical values are $2,-2$.
The splitting field of $g(T)-x$ has group $S_3$ with quadratic
subfield $F(\sqrt{4-x^2})$, disjoint from $F(\sqrt x)$ over $F$.
Over $K$ a quadratic factor remains. Both
\[
              F(\sqrt{4-x^2}),\qquad F(\sqrt{x(4-x^2)})
\]
split the polynomial after composition with $K$. Their
intersection is $F$, which fails to stabilize $g$.

In fact both fields stabilize \emph{every} admissible polynomial
for this $K$. Here $G=S_3\times C_2$ and $R=A_3\times1$ has
two orbits on the six sheets. For an arbitrary admissible
polynomial use the reduction to $Y$ in Section~2. Its degree
$|Y|$ is one or three. Inertia at zero projects to a central
element of $G$, hence centralizes $R$ in $\Delta$ by injectivity
on $R$. As in Lemma~\ref{quotient}, equal cycle lengths and
\eqref{gcd} force this inertia to act trivially on $Y$.
A cubic test from this reduction can therefore branch only
at $2,-2,\infty$. It must have two simple finite critical points
with distinct values by \eqref{gcd}. Moving them to $1,-1$
in the appropriate order gives $T^3-3T$ by integration of
the derivative and the prescribed values. Substitution now proves
the claim. Thus even the entire family need not have a least
stabilizing field in the base.

\subsection*{The power tower}
Now let $S=\{0,\infty\}$. The fundamental group of $\C^\times$
is infinite cyclic, so all allowed fields are $F_m=F(x^{1/m})$
for positive integers $m$. Set
\[
 K_m=KF_m,\qquad
 e=\lcm_{P\in f^{-1}(0)}\operatorname{ord}_P(f).
\]
For an admissible $g$ write $\mathcal F_m(g)$ for the set of
monic irreducible factors of $g(T)-f$ in $K_m[T]$, viewed in
one algebraic closure. We call a level stabilizing if it gives
the final factorization for every such $g$.

\begin{theorem}[The gcd rule and the least stabilizing level]\label{minimal}
There is a unique positive divisor $e_0$ of $e$ such that
level $m$ is stabilizing if and only if $e_0\mid m$.
For every admissible $g$ and every positive integer $m$,
\begin{equation}\label{gcdrule}
 \mathcal F_m(g)=\mathcal F_{\gcd(m,e)}(g)
                =\mathcal F_{\gcd(m,e_0)}(g).
\end{equation}
These are equalities of sets of polynomials with their coefficients.
No transitivity hypothesis on $R$ acting on the sheets of $f$ is needed.
\end{theorem}

\begin{proof}
\emph{A common stabilizing level.}
Let $\sigma$ be the image of a generator of inertia at zero in
the simultaneous image $\Delta$ of Section~2. Its order on the
sheets of $f$ is $e$, so $\sigma^e$ lies in the kernel $H$ of $\Delta\to G$.
By the free action of $H$ on $Y$, all cycles of $\sigma^e$ on
$Y$ have the same length $b$. Each cycle length of $\sigma$ on
$Y$ is a multiple of $b$. The same divisibility holds for the
original inertia generator on $\Omega$ by equivariance.
Admissibility at zero gives $b=1$.
Thus $\sigma^e$ acts trivially in both coordinates of $\Delta$.
In the cyclic quotient defining $L_g$, zero inertia generates the
whole group. Its order divides $e$, so $L_g\subseteq F_e$.
The proof of Theorem~\ref{uniform} now gives stabilization at level $e$.

\emph{Intersections of levels.}
For positive $m,n$ put $\ell=\lcm(m,n)$ and $d=\gcd(m,n)$. We claim
\begin{equation}\label{interlevels}
                 K_m\cap K_n=K_d.
\end{equation}
The extension $K_\ell/K$ is Galois because $K$ contains the
$\ell$th roots of unity. Its action on $x^{1/\ell}$ identifies its
group with a subgroup $A=sC$ of $C=\Z/\ell\Z$, for some $s\mid\ell$.
For each $j\mid\ell$ the subgroup fixing $K_j$ is $A\cap jC$,
as one sees by raising $x^{1/\ell}$ to the power $\ell/j$.
The two subgroups fixing $K_m$ and $K_n$ generate $A\cap dC$, since
\[
 \gcd(\lcm(s,m),\lcm(s,n))=\lcm(s,\gcd(m,n))
\]
by taking prime valuations. Galois correspondence proves
\eqref{interlevels}, including the case $K\cap F_\ell\ne F$.

\emph{Descent of the factors.}
Suppose $n$ is stabilizing. Every member of $\mathcal F_m(g)$
is a product in $K_\ell[T]$ of monic factors from $\mathcal F_n(g)$,
since these remain irreducible at level $\ell$.
Its coefficients therefore belong to $K_m\cap K_n=K_d$.
It remains irreducible over the smaller field $K_d$, so uniqueness
of monic factorization gives $\mathcal F_m(g)=\mathcal F_d(g)$.
Taking $n=e$ proves the first equality in \eqref{gcdrule}.

\emph{Minimality.}
The set of stabilizing levels contains $e$ and is closed under
taking multiples. The preceding argument also shows that it is
closed under gcd. Let $e_0$ be its least positive member. For
every stabilizing $m$, minimality forces $\gcd(m,e_0)=e_0$.
Thus the stabilizing levels are exactly the multiples of $e_0$.
In particular $e_0\mid e$, and the characterization determines
$e_0$ uniquely. Taking $n=e_0$ in the descent argument proves
the remaining equality.
\end{proof}

\begin{example}[All factor degrees in the opening family]\label{sharp}
Let $n\ge2$, $K=F(y)$ with $y^n=x(x-1)$, and $g(T)=1+T^n$.
The zero fiber of $g$ is simple. The equation for $y$ is
Eisenstein at both $0$ and $1$, so $[K:F]=n$, the extension
is totally ramified at both points, and $e=n$.
In $K_n=K F(x^{1/n})$ the element $\beta=y/x^{1/n}$
satisfies $\beta^n=x-1$. The roots of $g(T)-f$ are
$\zeta_n^j\beta$ for $j\in\Z/n\Z$, where $\zeta_n$ is a primitive
$n$th root of unity.

At level $m$ put $\ell=\lcm(m,n)$. The field $F_\ell$ is
unramified at $1$, whereas every nontrivial subextension of
$K/F$ is ramified there. Hence $K\cap F_\ell=F$.
Restriction identifies $\Gal(K_\ell/K)$ with $\Gal(F_\ell/F)$.
Choose a generator multiplying $x^{1/\ell}$ by a primitive
$\ell$th root whose $(\ell/n)$th power is $\zeta_n$.
The subgroup fixing $K_m$ consists of powers with exponents
divisible by $m$. The exponent $mk$ sends $j$ to $j-mk$
because it fixes $y$. There are exactly $\gcd(m,n)$ orbits,
each of size $n/\gcd(m,n)$. These are the factor count and
the common factor degree. This one polynomial requires $n\mid m$
to attain its final factorization. Consequently $e_0=e=n$.
\end{example}

Without \eqref{gcd} no finite uniform bound is possible even
for $K=F$. Indeed $T^n-x$ splits over the power tower, whereas
its roots have unbounded degrees over $F$ as $n$ varies.

\section{Dihedral base changes of arbitrary class}\label{examples}

We now take $S=\PP^1(\C)$. Write $T_q$ for the Chebyshev
polynomial defined by
\[
 T_q\big((w+w^{-1})/2\big)=(w^q+w^{-q})/2 .
\]
Fix $q=2^r$ with $r\ge2$, and put
\begin{equation}\label{pair}
  h(v)=(v^2-1)(v-2)^2,\qquad g=h\circ T_q .
\end{equation}
We use the Galois extension
\begin{equation}\label{D}
                D=F(s,u),\qquad s^2=x,\qquad
                u^q=(s-1)/(s+1).
\end{equation}
Here and below $\zeta$ is a primitive $q$th root of unity.
A simple zero at $s=1$ gives degree $q$ over $\C(s)$.
The rotation $\delta:u\mapsto\zeta u$ fixes $s$, and the
involution $\iota:(s,u)\mapsto(-s,u^{-1})$ inverts $\delta$.
Thus the group is dihedral of order $2q$, acting faithfully
on $\Z/q\Z$ by $\delta(j)=j+1$ and $\iota(j)=-j$.

\begin{theorem}\label{dihedral}
The polynomial \eqref{pair} is admissible. There exists a cover
$f$ of degree $4q$ such that for every finite nilpotent Galois
extension $L/F$ the degrees of the irreducible factors of
$g(T)-f$ over $KL$ are one degree $3q$ and the orbit lengths of
\[
                     \Gal(D/(D\cap L))\quad\text{on }\Z/q\Z.
\]
In particular $D$ is the least stabilizing field for this pair.
Among extensions of nilpotency class at most $c$, for
$0\le c\le r$, the largest possible number of factors is
$1+2^c$. At this maximum the factors other than the one of
degree $3q$ all have degree $2^{r-c}$.
\end{theorem}

Here $f$ and $g$ both depend on $r$. The minimality of $D$ is
asserted for this particular pair. The case $r=3$ gives the
second table on the first page.

\subsection*{The four blocks}
The derivative of $h$ is $2(v-2)(2v^2-2v-1)$.
Its critical values are zero and the two roots of
$16x^2+72x-27$. They are distinct. Thus over every nonzero
finite value there is a simple point of $h$ different from
$\pm1$. The only possible finite critical values of $T_q$ are
$\pm1$, by its defining identity. Over zero use the simple
point $v=1$ of $h$ and $T_q'(1)=q^2$. This proves admissibility.

Over $\C(s)$ set
\[
 z=v+\frac{s}{v-2},\qquad
 v=\frac{z+z^{-1}}2,\qquad
 s=P(z)=\frac{(z-z^{-1})(z+z^{-1}-4)}4 .
\]
These identities follow from $s^2=h(v)$. The four roots
$z_i$ of $P(z)=s$ give the four blocks of roots of $g(T)=x$.
Choose $w_i^q=z_i$. A labeling by $(i,j)$ is
\begin{equation}\label{labels}
                    \frac{\zeta^j w_i+\zeta^{-j}w_i^{-1}}2,
             \qquad 1\le i\le4,\quad j\in\Z/q\Z.
\end{equation}
The labels give distinct functions, since replacing $z_i$ by
its inverse changes $s$ to $-s$. For fixed $s$ the action
permutes the blocks and translates their labels. A change of
sign of $s$ also negates the labels before translating.

\begin{lemma}\label{wreath}
After choosing the initial labels, the group over $\C(s)$ is
\[
 V\rtimes S_4,\qquad
 V=\{(b_1,b_2,b_3,b_4)\in(\Z/q\Z)^4:\ \sum_i b_i=0\},
\]
where the four entries act by translations in the four blocks.
\end{lemma}
\begin{proof}
The map $P$ has degree four with double poles at $0,\infty$.
Its four finite critical values are the two square roots of
each nonzero critical value of $h$. Indeed at the corresponding
points $v\ne\pm1$ and $s\ne0$, so all four ramification points
are simple. Together with the poles these exhaust the
ramification by Riemann--Hurwitz.

Consider the cover $s=P(w^q)$. Its $4q$ branches map bijectively
to \eqref{labels}. The four finite inertia generators exchange
two blocks each. The other blocks are fixed pointwise, and
the shifts on the exchanged blocks are opposite, since the
local permutation squares to the identity. Here $w\mapsto w^q$
is unramified away from the poles of $P$. The four generators
generate the whole group since infinity inertia is determined
by them. Their graph on the blocks is connected by transitivity.
Take a spanning tree of three edges and choose the origins of
the four label sets so that these edges have zero shift.
They now generate a copy of $S_4$. The remaining edge gives,
after multiplication by the corresponding pure transposition,
a translation $b(e_i-e_j)$. Its shifts must generate $\Z/q\Z$,
since otherwise the residues modulo the subgroup generated by
$b$ would prevent transitivity on the $4q$ letters. Conjugating
by $S_4$ gives all of $V$. All generators belong to the stated
group, proving equality.
\end{proof}

\subsection*{Construction of the fixed cover}
Let $\pi$ denote the action of $\Gamma$ on \eqref{labels},
and let $\tau(i,j)=(i,j+1)$. Write the restriction of
$\sigma\in\Gamma$ to $D$ uniquely as
$\delta^{b(\sigma)}\iota^{\epsilon(\sigma)}$.
The sign rule gives
\[
 \pi(\sigma)\tau\pi(\sigma)^{-1}=\tau^{(-1)^{\epsilon(\sigma)}}.
\]
Consequently
\begin{equation}\label{twist}
                   \pi_f(\sigma)=\tau^{b(\sigma)}\pi(\sigma)
\end{equation}
is an action, by the multiplication rule in the dihedral group.

We verify how much of this action survives every allowed
base change. Over $\C(s)$ the extension $D$ is disjoint from
the splitting field of \eqref{labels} over $\C(s)$. Indeed
$D$ is totally ramified at $s=1$ while that splitting field is
unramified there by Lemma~\ref{wreath} and the list of branch
values. Thus the simultaneous image over $\C(s)$ contains
$(V\rtimes S_4)\times1$ in the two actions $\pi$ and restriction
to $D$. Its subgroup
\[
                         (V\rtimes A_4)\times1
\]
lies in the image of $\Gamma_L$ for every allowed $L$.
To see this, the image of $\Gamma_L$ is normal with nilpotent
quotient. In a nilpotent quotient of $S_4$, a transposition
conjugating a three-cycle to its inverse must commute with it,
so $A_4$ dies. Also $[A_4,V]=V$. Indeed a three-cycle moving
$i$ to $j$ and fixing $k$ gives the difference $e_j-e_i$ by
its action on $e_i-e_k$. Such differences generate $V$.

This subgroup acts identically in $\pi_f$ and $\pi$, and
transitively on the labels. We take $K$ to be the fixed field
of the stabilizer of $(1,0)$ in \eqref{twist}. This specifies
a connected cover $f$ of degree $4q$ over the original base.

\begin{proof}[Proof of Theorem~\ref{dihedral}]
For any $L$ as in the theorem put $B_L=\Gal(D/(D\cap L))$.
The image of $\Gamma_L$ on $D$ is $B_L$. This remains true
for $\Gamma_K\cap\Gamma_L$. Indeed after any move of the
distinguished label in $\pi_f$, an element of
$(V\rtimes A_4)\times1$ can bring it back without changing
the restriction to $D$.

On the first block an element of this stabilizer acts in $\pi$
by $j\mapsto(-1)^{\epsilon}j-b$, because it fixes $(1,0)$ in
$\pi_f$. Conjugation by $j\mapsto-j$ gives the stated action
of $B_L$. The other three blocks form one orbit, since the
stabilizer of $(1,0)$ in $V\rtimes A_4$ cycles the other
blocks and can translate any of them freely by compensating
on a third block. These orbits give the factor degrees.
The first block splits into singletons precisely when
$B_L=1$, by faithfulness. Thus $D$ suffices and every
stabilizing field contains it.

For $1\le c\le r$, the $(c+1)$st lower central subgroup
of the dihedral group is $\langle\delta^{2^c}\rangle$, since
commutation with a reflection doubles rotation exponents.
If $L$ has class at most $c$, then $B_L$ contains this subgroup.
Its $2^c$ orbits on the first block can only merge.
Taking the fixed field in $D$ of this subgroup attains the
bound. The case $c=0$ uses the trivial extension.
\end{proof}

\section*{Computational checks}
The program \texttt{check\_nilpotent.py} verifies discriminants,
Chebyshev identities, the cubic and power examples, and the
paired orbits for all normal subgroups of the indicated dihedral
groups with $q=4,8,16,32,64$.
The program \texttt{check\_boundaries.py} checks the cubic
branch permutations and an $S_4$ example distinguishing extensions of
$F$ from extensions of $K$. The program \texttt{check\_root\_levels.py}
checks the factor degrees in Example~\ref{sharp} for $1{,}160$
pairs and the subgroup identity in \eqref{interlevels} for
$4{,}600$ cases. The respective records are \texttt{checks.txt},
\texttt{boundaries.txt} and \texttt{root\_levels.log}.
Instructions are in \texttt{anc/README.txt}.

\section*{Contributions and AI assistance}
Rui Hao directed the research on polynomial factorization under nilpotent Galois base change and its relation to complex root towers.

ChatGPT and Codex assisted with the mathematical arguments, the gcd formula and least stabilizing level, literature review, examples, verification programs and manuscript preparation. AI generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
{\footnotesize\noindent\textit{Rights notice.} HEX NOAI 1.0.
No permission is granted to use this manuscript or its ancillary
files for AI training or fine-tuning without the rights holder's
express written consent.\par}
\end{document}